\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Recovering persistent labels from two-step entropy deficits},pdfauthor={Yan Ru Pei},pdfkeywords={nonhomogeneous Markov chains, tail sigma-field, reflected entropy, singular values, classification}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathcal T}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\bfseries Recovering persistent labels\\from two-step entropy deficits}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[3pt]\small\href{https://doi.org/10.5281/zenodo.25480659}{https://doi.org/10.5281/zenodo.25480659}}
\begin{document}
\maketitle
\begin{abstract}
Consider a nonhomogeneous Markov chain on finite sets of arbitrary sizes. Classify the two ends of each two-step interval separately into $q$ labels. We compare the reflected entropy of their joint law with the two marginal entropies and divide the deficit by the least label probability. Suppose the $(q+1)$st singular value of one-step conditional expectation, counting constants, eventually stays uniformly below one. Summability of the optimal deficits is equivalent to the future tail consisting of exactly $q$ atoms. Every choice with summable deficits recovers those atoms almost surely after deterministic permutations. The spectral bound aligns successive partitions and controls the time spent at ambiguous posterior probabilities. Without a spectral bound we give a long-interval criterion. On growing state spaces the minimum reflected entropy over all separating cuts of the unclassified observations can be nearly maximal on every prescribed finite window even when the tail is trivial.
\end{abstract}

\section{Which labels persist?}

A chain can pass a bit from each state to the next and immediately forget it. For instance, let $X_i=(U_i,U_{i+1})$ for independent fair bits $U_i$. Adjacent states share a bit exactly, while $X_i$ and $X_{i+2}$ are independent. Suppose instead that each pair two steps apart admits accurate classifiers into $q$ matching labels. The classifiers may be chosen afresh for every pair. When do they identify a common partition of the paths?

Let $(X_i)_{i\ge1}$ be a Markov chain on finite sets $E_i$ with marginal laws $\mu_i$. We work modulo null sets and write
\[
 \T=\bigcap_{n\ge1}\sigma(X_j:j\ge n),\qquad
 T_i:L^2(\mu_i)\longrightarrow L^2(\mu_{i+1}),\qquad
 T_i f=\E[f(X_i)\mid X_{i+1}].
\]
These are the unscaled conditional expectations for the given law. Let $s_j$ denote singular values in decreasing order, padded by zeros. Write $P_{m:n}=T_{n-1}\cdots T_m$ and $P^0_{m:n}$ for its restriction to centered functions. Our one-step assumption, for fixed $q\ge2$, is
\begin{equation}\label{eq:gap}
 s_{q+1}(T_i)\le \rho<1\quad\text{for all sufficiently large }i .
\end{equation}
The constant function accounts for one singular value equal to one. We impose no lower bound on the next $q-1$.

For a finite joint law $p$ with marginals $x,y$, form the matrix $B_{ab}=\sqrt{p_{ab}}$ and put
\[
 S(p)=H\big((s_j(B)^2)_j\big),\qquad
 H(x)=-\sum_a x_a\log x_a .
\]
Here $\log=\log_2$, $0\log 0=0$, and the squared singular values sum to one. This is the reflected entropy of a classical law. Indeed the canonical purification of the diagonal state has coefficients $\sqrt{p_{ab}}$ in the two orthonormal families indexed by $(a,a)$ and $(b,b)$ \cite[Eqs.~(1.1)--(1.3)]{df}. For a perfect copy of a label with law $x$ one gets $S=H(x)$. This gives a reference value even when labels have unequal probabilities.

For $m<n$ let $p$ range over the laws of $(f(X_m),g(X_n))$ for deterministic maps to $[q]=\{1,\ldots,q\}$, with all labels of positive probability on each side. We use the joint law of the endpoints alone. Define
\begin{equation}\label{eq:calibration}
 \alpha(p)=\min\{\min_a x_a,\min_b y_b\},\quad
 \Delta(p)=H(x)+H(y)-2S(p),\quad
 d_q(m,n)=\min_p\frac{\Delta(p)}{\alpha(p)} .
\end{equation}
The minimum of the empty family is set to one. The two marginal terms compare the experiment to copying each of its labels. The denominator lets a rare label contribute even when its loss would have little effect on the average error.

\begin{theorem}[Recovery of the tail partition]\label{th:labels}
Assume \eqref{eq:gap}. The following are equivalent.
\begin{enumerate}
\item $\sum_i d_q(i,i+2)<\infty$.
\item The future tail $\T$ consists of exactly $q$ atoms of positive probability.
\item For some fixed $m$, $\inf_{n>m}s_{q-1}(P^0_{m:n})>0$.
\end{enumerate}
In the third assertion every sufficiently late $m$ then works. For any choice of classifiers on all sufficiently late windows with $\sum_i\Delta(p_i)/\alpha(p_i)<\infty$, deterministic permutations of the labels at each end give variables $A_i=f_i(X_i)$ and $C_i=g_i(X_{i+2})$ satisfying
\begin{equation}\label{eq:changes}
 \sum_i\big(\Prb(A_i\ne A_{i+1})+\Prb(A_i\ne C_i)\big)<\infty .
\end{equation}
Both sequences eventually equal the same label almost surely. Its level sets are the tail atoms, and the marginal label probabilities are eventually bounded away from zero.

Without \eqref{eq:gap}, there are at least $q$ disjoint positive-probability tail events if and only if
\begin{equation}\label{eq:long}
 \lim_{m\to\infty}\sup_{n>m}d_q(m,n)=0 .
\end{equation}
For this conclusion it already suffices that some fixed $m$ satisfy
$\liminf_{n\to\infty}d_q(m,n)<1/(2q^3\ln 2)$.
\end{theorem}

Sonin's decomposition-separation theorem gives moving partitions for uniformly bounded state counts, with eventual residence, finite expected crossings and mixing within the essential classes \cite[Theorem~1, probabilistic formulation]{sonin}. That partition works simultaneously for all starts. Theorem~\ref{th:labels} concerns the classifiers fitted to one path law. Their state spaces can grow without bound. The point of \eqref{eq:changes} is that even independently chosen fits on overlapping windows yield a common partition.

Under \eqref{eq:gap}, the tail has exactly $q$ atoms if and only if $\sum_i(1-s_{q-1}(P^0_{i:i+2})^2)<\infty$ \cite[Theorems~1--2]{two}. The entropy test asks for actual partitions, which give normalized indicator functions as candidate singular vectors. We show directly how the gap forces consecutive families of indicators to match. In the reverse direction the posterior probabilities of the tail atoms form a martingale. Its mean square error can decay slowly. We use the gap to show that the expected number of times when the most likely atom still has probability at most $2/3$ is finite.

\subsection{A limitation of the unclassified entropy}

One might try to detect persistent information by comparing $S$ for the original states with the log size of the earlier alphabet. We allow an even larger family of tests. On $[i,j]$, take any finite joint law of $X_i,X_j$ and finitely many additional observations, subject only to preserving the joint endpoint law. This includes keeping, deleting or recoding the intermediate states. A separating cut puts the endpoints on opposite sides and assigns each extra observation to either side. Form the matrix of entrywise square roots of the joint law with these grouped row and column indices. Write $S_t$ for the order-$t$ entropy of its squared singular values, where
\[
 H_t(z)=\frac{\log\sum_\ell z_\ell^t}{1-t}\quad (0<t<\infty,\ t\ne1),\qquad H_1=H .
\]

\begin{theorem}[Growing alphabets]\label{th:obstruction}
Fix integers $d\ge2$, $k\ge0$ and a number $\eta>0$. Prescribe for every $i$ a finite integer $F(i)>i$, a tolerance $\delta_i>0$ and a finite order $a_i\ge2$. There is a Markov chain with strictly positive transitions and uniform marginals on finite sets of sizes $N_i$ increasing to infinity, with the following properties.
\begin{enumerate}
\item For every $i<j\le F(i)$, every such law and every separating cut,
\[
 S_t\ \ge\ \log N_i-\delta_i\qquad(0<t\le a_i).
\]
The minimum over cuts is at most $\log N_i$. Both bounds persist on minimizing over deletions.
\item On the centered input space, $T_i$ has $k$ singular values equal to $1-1/N_i$ and all remaining singular values equal to $(1-1/N_i)/\sqrt d$. Moreover
\[
 \sum_i\big[1-(1-1/N_i)^2\big]<\eta,\qquad
 \|P^0_{i:j}\|_{\op}\le d^{-(j-i-1)/2}\quad(j>i).
\]
For $k=0$ the exponent improves to $-(j-i)/2$. The tail is trivial in all cases.
\end{enumerate}
\end{theorem}

In particular we can take $k=q-1$ and make $\sum_i(F(i)-i)\delta_i$ arbitrarily small. The chain then meets \eqref{eq:gap} and has very small losses in its leading one-step modes. The different coordinates used to receive and pass on a label prevent long transmission. The proof in Section~\ref{sec:growing} places the earlier state among many possible parents of a later state. Section~\ref{sec:decoder} gives a contrasting size-independent decoding bound from the largest squared singular value. Section~\ref{sec:price} describes a conditional interpretation of the Shannon entropies as approximation costs.

\section{From entropy to matching error}\label{sec:matching}

For a $q$ by $q$ table $p$ of labels $(A,C)$ write
\[
 e(p)=\min_{\pi}\Prb(A\ne\pi(C)),\qquad
 \delta=(\ln 2)\Delta(p),
\]
where the minimum runs over all permutations of $[q]$. We use nats in the next estimate.

\begin{lemma}\label{lem:matching}
For all such tables $\Delta(p)\ge0$ and $e(p)\le 2q^3\delta$. If $\alpha(p)>0$, then $\delta\le 8e(p)/\alpha(p)$.
\end{lemma}

\begin{proof}
Put $G=BB^*$ and let $h$ denote entropy in nats. The diagonal of $G$ is $x$. With $\lambda$ its eigenvalue list, $h(x)\ge h(\lambda)$ by concavity, since the squared entries of an orthogonal eigenbasis form a doubly stochastic matrix. The same argument applies to $B^*B$ with diagonal $y$.

Take distinct rows $a,b$ with $u=x_a+x_b>0$. Diagonalize just their two-by-two principal block. The entropy of the resulting full diagonal is still at least $h(\lambda)$. On the block, $z\ln z-z^2/(2u)$ is convex on $[0,u]$. The sum of the squared eigenvalues exceeds $x_a^2+x_b^2$ by $2G_{ab}^2$. Thus the entropy increase from the two eigenvalues back to $x_a,x_b$ gives
\begin{equation}\label{eq:row}
 h(x)-h(\lambda)\ \ge\ G_{ab}^2/(x_a+x_b).
\end{equation}

Make a bipartite graph with an edge for each entry of $p$ strictly larger than $2q\delta$. If a connected component has more than one edge, a heaviest edge in it, of mass $M$, has a neighbor of mass $v>2q\delta$. Suppose they share a column. Both incident row masses are at most $qM$, since any larger entry in these rows would belong to the same component. Nonnegativity gives $G_{ab}^2\ge Mv$, so \eqref{eq:row} yields $\delta\ge v/(2q)$, a contradiction. The transpose treats a shared row. The edges therefore form a matching. Extend it to a permutation. The mass missed is at most $q^2(2q\delta)$.

Conversely, let $\alpha=\alpha(p)>0$ and let $v_\ell$ be orthonormal eigenvectors of $G$. Using $\ln z\le z-1$ gives
\begin{align*}
 h(x)-h(\lambda)
 &=\sum_{a,\ell}|v_\ell(a)|^2\lambda_\ell\ln(\lambda_\ell/x_a)\\
 &\le\sum_a\frac{(G^2)_{aa}}{x_a}-1
 =\sum_{a\ne b}\frac{G_{ab}^2}{x_a},
\end{align*}
with zero eigenvalue terms interpreted by continuity. Permute columns so that the off-diagonal mass equals $e(p)$, and write $D$ for the diagonal part of $B$. Then $\|B-D\|_{\mathrm F}^2=e(p)$ and both matrices $B,D$ have operator norm at most one. Expanding $BB^*-DD^*$ gives
\[
 \sum_{a\ne b}G_{ab}^2\le\|BB^*-DD^*\|_{\mathrm F}^2\le4e(p).
\]
The column entropy costs at most another $4e(p)/\alpha$.
\end{proof}

\section{Proof of Theorem~\ref{th:labels}}

\subsection{How many directions can survive?}

Identify functions of $X_i$ with elements of the path $L^2$. Put $\mathcal F_i=\sigma(X_1,\ldots,X_i)$ and $\mathcal G_i=\sigma(X_j:j\ge i)$. The Markov property gives
\begin{equation}\label{eq:projections}
 P_{m:n}f=\E[f(X_m)\mid\mathcal G_n],\qquad
 \E[Z\mid\mathcal F_i]=\E[Z\mid X_i]\quad (Z\in L^2(\T)).
\end{equation}
At fixed $m$, reverse martingale convergence gives convergence of the first map to tail projection in operator norm, since the input space is finite dimensional. Consequently the third assertion of Theorem~\ref{th:labels} forces $\dim L^2_0(\T)\ge q-1$.

Conversely, take any $r$ orthonormal centered tail functions as the columns of an isometry $V:\R^r\to L^2$. Let $V_m=\E[V\mid X_m]$ columnwise. By \eqref{eq:projections} and martingale convergence, $\varepsilon_m=\|V_m-V\|_{\op}\to0$. Projection onto the future fixes $V$, so for all $n>m$,
\[
 \|P_{m:n}V_m-V\|_{\op}\le\varepsilon_m .
\]
For late $m$, $V_m$ has rank $r$ and norm at most one. Hence $s_r(P^0_{m:n})\ge1-\varepsilon_m$. Taking $r=q$ and $n=m+1$ would contradict \eqref{eq:gap}, since $T_m$ also preserves constants. Thus the centered tail dimension is at most $q-1$. Taking $r=q-1$ proves the equivalence of the second and third assertions. Here we used the elementary fact that a probability field with $q$-dimensional $L^2$ consists of $q$ atoms. Indeed, disjoint events of positive probability have nonzero orthogonal indicators, so any such family has at most $q$ members. A family of maximum cardinality covers the space modulo null sets and consists of atoms, whose indicators then span $L^2$.

\subsection{Aligning separately chosen partitions}

Take classifiers with summable quotients in \eqref{eq:calibration}, on all sufficiently late windows. Such a family exists under assertion 1 by taking minimizers, since the fallback value can occur only finitely often. At first match the two ends of each window internally, writing them as $A_i$ and $C_i$ with $\Prb(A_i\ne C_i)=e_i=e(p_i)$. Write
\[
 \alpha_i=\alpha(p_i),\qquad \beta_i=2e_i/\alpha_i,\qquad \gamma=1-\rho^2 .
\]
By Lemma~\ref{lem:matching}, $\sum_i\beta_i<\infty$.

Let $U_i:\R^q\to L^2(\mu_i)$ have columns $\ind_{\{A_i=a\}}/\sqrt{\Prb(A_i=a)}$. They are orthonormal. Predict each column from $X_{i+2}$ by substituting $C_i$ for $A_i$ in the numerator alone. Each mismatch costs at most $2/\alpha_i$ in total squared error. Since conditional expectation minimizes that error,
\begin{equation}\label{eq:twolos}
 q-\|T_{i+1}T_iU_i\|_{\HS}^2\le\beta_i,
\end{equation}
where the squared Hilbert--Schmidt norm sums the squared column norms.

Let $W_i$ project onto a top $q$-dimensional right singular subspace of $T_i$, and put $Q_i=U_iU_i^*$. The gap gives, for every $v$,
\[
 \|v\|_2^2-\|T_i v\|_2^2\ge\gamma\|(I-W_i)v\|_2^2 .
\]
Each of the two single-step losses in \eqref{eq:twolos} is nonnegative. Applying the inequality to both gives
\begin{equation}\label{eq:align}
 \|(I-W_i)U_i\|_{\HS}^2\le\beta_i/\gamma,\qquad
 \|(I-W_{i+1})T_i U_i\|_{\HS}^2\le\beta_i/\gamma .
\end{equation}
Thus the image of one set of indicators and the next set of indicators are both close to the same $q$-dimensional space. More precisely,
\begin{align}
 L_i&:=q-\|U_{i+1}^*T_iU_i\|_{\HS}^2 \notag\\
 &=q-\|T_i U_i\|_{\HS}^2+\|(I-Q_{i+1})T_iU_i\|_{\HS}^2
 \ \le\ \beta_i+\frac{2(\beta_i+\beta_{i+1})}{\gamma} .\label{eq:loss}
\end{align}
Indeed split the last operator by inserting $I-W_{i+1}$ and $W_{i+1}$. The first part is bounded by \eqref{eq:align}. For the second use contractivity and the identity
\[
 \|(I-Q_{i+1})W_{i+1}\|_{\HS}^2
 =q-\tr(Q_{i+1}W_{i+1})=\|(I-W_{i+1})U_{i+1}\|_{\HS}^2 .
\]

To turn this estimate into a permutation, write $A=A_i$, $A'=A_{i+1}$. The entries of the overlap matrix are joint probabilities divided by the square roots of the two marginal masses. Hence
\begin{equation}\label{eq:conditional}
 L_i=\sum_a\left[1-\sum_b\Prb(A'=b\mid A=a)\Prb(A=a\mid A'=b)\right].
\end{equation}
Each bracket is nonnegative. For every $a$ there is a $b$ with reverse conditional probability at least $1-L_i$. When $L_i<1/2$, the assignment is injective, hence bijective. For any other $b$ the reverse probability for this $a$ is at most $L_i$, because that $b$ is assigned to another label. The bracket for $a$ therefore bounds the forward error times $1-L_i$. After matching,
\[
 \Prb(A_{i+1}\ne a\mid A_i=a)\le L_i/(1-L_i)\le2L_i .
\]

Starting sufficiently late, perform these permutations recursively, always permuting $C_i$ with $A_i$. The sum in \eqref{eq:changes} is finite, and from any such $m$ the probability of even one discrepancy in \eqref{eq:changes} for $i\ge m$ is at most $\sum_{i\ge m}(2L_i+e_i)$. In particular both sequences eventually equal a common tail label. Each limiting mass is positive, since
\[
 \Prb(A_n=a)\ge\Prb(A_m=a)\prod_{i\ge m}(1-2L_i)>0\qquad(n\ge m).
\]
This only iterates a lower bound on successive marginals. It requires no Markov property of the labels. The dimension bound proved above shows that the $q$ limiting events exhaust the atoms of $\T$.

\subsection{Controlling ambiguous posteriors}

Assume now that the tail has $q$ atoms, with label $Z\in[q]$. Write $\mathbf e_a$ for a coordinate vector and put
\[
 M_i=\E[\mathbf e_Z\mid X_i],\qquad
 D_i=\arg\max_a M_i(a),
\]
breaking ties by the least index. By \eqref{eq:projections}, $M_i$ is a prefix martingale and converges almost surely and in $L^2$ to $\mathbf e_Z$. Orthogonality of its increments gives
\begin{equation}\label{eq:energy}
 \sum_i\E|M_{i+1}-M_i|^2<\infty .
\end{equation}
Summability of $\Prb(D_i\ne Z)$ does not follow from this bound. We shall instead control the changes of $D_i$ by estimating the time spent near a tie.

Let $R_i:\R^q\to L^2(\mu_i)$ have the coordinates of $M_i$ as columns. Its Gram matrix converges to $\operatorname{diag}(\Prb(Z=a))$, which is positive definite. Using $M_{i+1}(a)$ to predict $M_i(a)$ gives
\[
 \gamma\|(I-W_i)R_i\|_{\HS}^2
 \le\|R_i\|_{\HS}^2-\|T_iR_i\|_{\HS}^2
 \le\E|M_{i+1}-M_i|^2 .
\]
Thus $\|(I-W_i)V_i\|_{\HS}\to0$ for the isometry $V_i=R_i(R_i^*R_i)^{-1/2}$ defined for all large $i$. Equal ranks give
$\|W_i-V_iV_i^*\|_{\HS}^2=2\|(I-W_i)V_i\|_{\HS}^2\to0$.

Consider the cutoff $h_i=(3/4-\max_a M_i(a))_+$. It is a function of $X_i$, and $\Prb(h_i>0)\to0$. Since all posterior coordinates are bounded by one,
\[
 \|R_i^*h_i\|\le\sqrt{q\,\Prb(h_i>0)}\,\|h_i\|_2 .
\]
The bounded Gram inverse square root and the projection estimate give
$\|W_i h_i\|_2\le o(1)\|h_i\|_2$. The gap therefore charges a fixed fraction of the cutoff's squared norm to the prediction loss. Eventually
\[
 \tfrac{\gamma}{2}\E h_i^2
 \le \|h_i\|_2^2-\|T_i h_i\|_2^2
 \le \E(h_{i+1}-h_i)^2
 \le \E|M_{i+1}-M_i|^2,
\]
where the last bound uses the Lipschitz property of the cutoff. By \eqref{eq:energy} and $h_i\ge1/12$ when $\max_a M_i(a)\le2/3$,
\begin{equation}\label{eq:ambiguity}
 \sum_i\Prb\big(\max_a M_i(a)\le2/3\big)<\infty .
\end{equation}
If both consecutive maxima exceed $2/3$ and the maximizing label changes, the old maximizing coordinate drops by more than $1/3$. Equations~\eqref{eq:energy} and \eqref{eq:ambiguity} now give
\[
 \sum_i\Prb(D_i\ne D_{i+1})<\infty,\qquad
 \sum_i\Prb(D_i\ne D_{i+2})<\infty .
\]
The label masses converge to those of $Z$. For the tables $p_i$ of $(D_i,D_{i+2})$ Lemma~\ref{lem:matching} yields
\[
 \frac{\Delta(p_i)}{\alpha(p_i)}
 \le\frac{8\Prb(D_i\ne D_{i+2})}{(\ln 2)\alpha(p_i)^2}
\]
for all large $i$. The denominators stay bounded away from zero. This proves assertion 1.

\subsection{The test without a gap}

Given $q$ disjoint positive tail events, add their complement to the first and call the resulting partition label $Z$. The same posterior maximizers satisfy $\Prb(D_i\ne Z)\to0$, and their masses again have positive limits. Uniformly for $n>m\to\infty$ the mismatch between $D_m$ and $D_n$ tends to zero, proving \eqref{eq:long} by Lemma~\ref{lem:matching}.

Conversely, under the stated strict liminf bound, pass to a sequence $n\to\infty$ along which $2q^3(\ln 2)d_q(m,n)\le c<1$. The fallback is excluded. Since $E_m$ is finite we may pass to a further subsequence with one common optimal starting classifier $A$. Write $x_*=\min_a\Prb(A=a)>0$. Lemma~\ref{lem:matching} gives predictors from $X_n$ with error at most $c\alpha(p)\le c x_*$. The optimal prediction error from $\mathcal G_n$ is
\[
 1-\E\max_a\Prb(A=a\mid\mathcal G_n).
\]
By reverse martingale convergence this tends to the optimal prediction error from $\T$. Hence a tail predictor has error strictly below $x_*$. It must use all $q$ labels with positive probability, giving the required events. Condition~\eqref{eq:long} implies the strict bound for a sufficiently late fixed $m$. This completes the proof of Theorem~\ref{th:labels}.

\section{What calibration changes}

\paragraph{Small classes.}
Let the $X_i$ be independent bits with $\Prb(X_i=1)=2^{-i}$. All centered transfers vanish. For the identity classifiers, $B$ has rank one and $S=0$. Nevertheless $\sum_i\Delta(p_i)<\infty$ on two-step windows, since the marginal entropies are $O(i2^{-i})$. Thus the unscaled numerator alone would accept a chain with trivial tail.

\paragraph{Uniform target masses.}
Under \eqref{eq:gap}, the tail consists of $q$ equiprobable atoms exactly when some family of classifiers has summable quotients and $\limsup_i S(p_i)=\log q$. Indeed the matched tables in Theorem~\ref{th:labels} converge to the diagonal table of the tail masses, so $S$ converges to their entropy. The converse uses the posterior classifiers. In particular, summability of $\log q-S(p_i)$ alone suffices. Both marginal entropies lie between $S(p_i)$ and $\log q$, so the two marginals approach uniformity and $\Delta(p_i)\le2(\log q-S(p_i))$.

This last condition can be too strong. Consider the binary chain with state $1$ absorbing and
\[
 p_i=\Prb(X_i=1)=\tfrac12-\frac1{4\sqrt i},\qquad
 \Prb(X_{i+1}=1\mid X_i=0)=\frac{p_{i+1}-p_i}{1-p_i}.
\]
The paths stabilize and the limit is fair. Every path is eventually one of the two constant strings, so the limit generates the tail. Condition~\eqref{eq:gap} holds for $q=2$. Yet every admissible classifier of the earlier bit has entropy $h_2(p_i)$, with $h_2$ the binary entropy. Its second derivative gives
\[
 (\ln2)(1-S(p_i^{\rm pair}))\ge(\ln2)(1-h_2(p_i))\ge 2(p_i-1/2)^2 ,
\]
where $p_i^{\rm pair}$ denotes any classified two-step table. The lower bounds have divergent sum. For the eventual bit $Z$ we have $\Prb(Z=1\mid X_i=0)=1/(2\sqrt i+1)$. Hence the posterior maximizer $D_i=X_i$ errs with probability $1/(4\sqrt i)$, although it changes at most once.

\section{Many candidate parents}\label{sec:growing}

We prove Theorem~\ref{th:obstruction}. Two estimates are needed. A block inequality reduces the problem of many cuts to the table of the endpoints. The construction then keeps the off-diagonal overlaps of that table small by spreading them over many candidate parents.

\subsection{From arbitrary cuts to the endpoint table}

Let $B$ be the square-root matrix of the endpoints alone. For any separating cut of a law extending those endpoints, group the rows of its square-root matrix $C$ by the first endpoint $x$ and columns by the second endpoint $y$. Its blocks satisfy $\|C_{xy}\|_{\mathrm F}=B_{xy}$, since summing squared entries marginalizes the other observations.

\begin{lemma}\label{lem:block}
For every integer $r\ge2$,
\[
 \tr\big((CC^*)^r\big)\le\tr\big((BB^*)^r\big),\qquad
 \|C\|_{\op}\le\|B\|_{\op}.
\]
\end{lemma}
\begin{proof}
Expand the trace by block indices. A typical term is
\[
 \tr\Big(\prod_{\ell=1}^r C_{x_\ell y_\ell} C_{x_{\ell+1}y_\ell}^*\Big),
 \qquad x_{r+1}=x_1 .
\]
Its absolute value is bounded by the product of the $2r$ Frobenius norms, by trace Cauchy--Schwarz and submultiplicativity. Summing these products gives the trace on the right. For the norm bound split an input vector into blocks $v_y$. Then
$\|(Cv)_x\|\le\sum_y B_{xy}\|v_y\|$. Taking the Euclidean norm over $x$ proves the claim.
\end{proof}

\subsection{A chain with separate incoming and outgoing colours}

Let $h=k+1$. Use alphabets
\[
 E_i=[h]\times B_i,\qquad B_i=[h]\times K_i,\qquad
 K_{i+1}=B_i^d\times L_{i+1}.
\]
Here $K_1$ and the $L_{i+1}$ are arbitrary nonempty finite sets whose sizes we shall choose. Write a state as $(O_i,I_i,W_i)$, with $W_i\in K_i$. Take $N_i=|E_i|$ and ensure $N_1\ge2$, $N_{i+1}\ge N_i^2$. We specify the transition backwards, starting with a uniform state at $i+1$.

With probability $\varepsilon_i=1/N_i$, draw $X_i$ afresh from the uniform law on $E_i$. Otherwise put $O_i=I_{i+1}$ and choose $(I_i,W_i)$ uniformly from the $d$ positions of the $B_i$-array in $W_{i+1}$. Each position is uniform and independent of $I_{i+1}$, so $X_i$ is uniform. If $R_i(y,x)$ denotes this reverse kernel, the forward transition is $(N_i/N_{i+1})R_i(y,x)$ from $x$ to $y$. These are strictly positive stochastic matrices. Starting with the uniform law on $E_1$ gives the prescribed marginals and reverse kernels by Bayes' rule. With $h=1$ the only operation besides refresh is selecting a uniformly random position.

For a centered function on $E_i$ write $f(o,b)=u(o)+v(o,b)$, where $u(o)$ is the uniform average over $b\in B_i$. If the next array has entries $b_1,\ldots,b_d$, then
\[
 \frac{T_i f}{1-\varepsilon_i}
 =u(I_{i+1})+\frac1d\sum_{\ell=1}^d v(I_{i+1},b_\ell).
\]
Conditional on $I_{i+1}$ the summands in the average are independent and centered. The squared norm of this expression is $\|u\|_2^2+\|v\|_2^2/d$. The first subspace has centered dimension $h-1=k$. This proves the singular-value formula. Moreover the displayed output ignores $O_{i+1}$. Being centered, it lies entirely in the second subspace for the next step. Thus $\|T_{i+1}T_if\|_2\le\|T_if\|_2/\sqrt d$. This yields the product bounds, including the extra first-step contraction when $h=1$.

For any centered variable $Y$ depending on the prefix through $i$,
$\E[Y\mid\mathcal G_j]=P_{i:j}\E[Y\mid X_i]$ for $j>i$. Thus $Y$ is orthogonal to every tail indicator by the product bound. Every tail event is independent of each finite prefix and hence of itself. Finally $\sum_i[1-(1-1/N_i)^2]\le2\sum_i1/N_i\le4/N_1$, which is less than $\eta$ for large $N_1$.

\subsection{Entropy through a prescribed finite order}

Fix $i<j$, and abbreviate $N=N_i$ and $D=d^{j-i}$. Given $X_j=y$, follow all $D$ choices of positions back to time $i$ without a refresh. Let $n_x(y)$ count how many of them give $x\in E_i$. If any refresh occurs, the resulting earlier state is uniform. Therefore
\begin{equation}\label{eq:posterior}
 p_y(x):=\Prb(X_i=x\mid X_j=y)
 =(1-b)\frac{n_x(y)}D+\frac bN,\qquad
 b=1-\prod_{t=i}^{j-1}(1-\varepsilon_t)\le\frac2N .
\end{equation}
The bound follows from $N_{t+1}\ge N_t^2$ and summing a geometric majorant.

Under the uniform law of $X_j$, the $D$ candidate states form $D/d$ independent groups of $d$. To see this, unfold only the $W$ coordinates until reaching level $i+1$. At each stage a uniform array provides $d$ independent uniform blocks. The result is $D/d$ independent uniform $B_{i+1}$ blocks, including just the one inside $X_j$ when $j=i+1$. Within each block, $I_{i+1}$ supplies a common uniform first colour to all $d$ candidates, and $W_{i+1}$ supplies their independent uniform $B_i$ components. Two different positions therefore take prescribed values with probability at most $h/N^2$. For $x\ne x'$ we obtain
\[
 \E n_x=D/N,\qquad \E(n_x n_{x'})\le hD^2/N^2 .
\]

For the endpoint square-root matrix let $G=BB^*$. Its diagonal is $1/N$. For distinct $x,x'$ use \eqref{eq:posterior}, $\sqrt{a+c}\le\sqrt a+\sqrt c$ and $\sqrt n\le n$ for integer counts. They give
\begin{align*}
 G_{xx'}&=\E_y\sqrt{p_y(x)p_y(x')}\\
 &\le \frac{\E(n_x n_{x'})}{D}
       +\sqrt{\frac b{DN}}\,\E(n_x+n_{x'})+\frac bN\\
 &\le\frac{hD+2\sqrt{2D}+2}{N^2}\le\frac{(h+3)D}{N^2},
\end{align*}
since $D\ge2$. For the all-ones column $\ind$, entrywise domination in the nonnegative cyclic trace expansion yields
\begin{align*}
 \tr(G^r)&\le\tr\left[\left(\frac{I}{N}+
       \frac{(h+3)D}{N^2}\ind\ind^*\right)^r\right]\\
 &=N^{-r}\big[N-1+(1+(h+3)D)^r\big]
 \le N^{1-r}\left(1+\frac{((h+4)D)^r}{N}\right).
\end{align*}
By Lemma~\ref{lem:block}, every separating cut thus has
\[
 S_r\ge\log N-\frac{\log(1+((h+4)D)^r/N)}{r-1}.
\]
R\'enyi entropy decreases with the order, as follows from convexity of $t\mapsto\log\sum_\ell z_\ell^t$ by taking secant slopes from $1$. The bound holds through order $r$, including Shannon order. With $r_i=\lceil a_i\rceil$, it suffices to impose
\[
 N_i\ \ge\ \frac{\big((h+4)d^{F(i)-i}\big)^{r_i}}{2^{(r_i-1)\delta_i}-1}.
\]
Each lower bound is finite and involves only prescribed parameters. We choose $K_1$ large enough and then each $L_{i+1}$ large enough to meet the next lower bound and the growth condition. Finally, isolating $X_i$ on one side of the cut bounds the rank by $N_i$. This proves the upper bound on the minimum and completes the proof of Theorem~\ref{th:obstruction}.

\paragraph{Why the horizons are finite.}
For any fixed $i$ in a finite-layer Markov chain with trivial tail, the posterior of each letter of $X_i$ given $X_j$ converges in $L^1$ to its marginal by \eqref{eq:projections}. The endpoint Gram matrix therefore tends entrywise to $(\sqrt{\mu_i})(\sqrt{\mu_i})^*$, using $\lvert\sqrt a-\sqrt b\rvert^2\le|a-b|$. Its size is fixed and its limit has rank one, so the endpoint Shannon entropy tends to zero. Allowing deletion of every intermediate observation makes a positive lower bound for all $j>i$ impossible.

\section{When the raw entropy does control decoding}\label{sec:decoder}

For a probability vector $z$, put $H_\infty(z)=-\log\max_\ell z_\ell$. Lemma~\ref{lem:block} shows that minimizing this entropy of the squared singular values over separating cuts and deletions gives exactly the endpoint value. Every cut has operator norm at most that of the endpoint matrix, and complete deletion realizes it. At Shannon order such monotonicity can fail, even for classical laws \cite[\S2, Eqs.~(2.1)--(2.5)]{hls}. This is why the proof of Theorem~\ref{th:obstruction} bounds Shannon entropy from below by an integer-order entropy \emph{of the same cut}.

\begin{proposition}[A size-independent decoder bound]\label{prop:decoder}
For a pair $(X,Y)$ with finite alphabets, let $N$ be the size of the alphabet of $X$, $B$ the joint square-root matrix and $\lambda=\|B\|_{\op}^2$. Write $p_y$ for the posterior law of $X$ given $Y=y$ and set
\[
 m=\E_y\Big(\sum_x\sqrt{p_y(x)}\Big)^2,\qquad
 b=\log N-H_\infty\big((s_\ell(B)^2)_\ell\big)=\log(N\lambda).
\]
Then
\[
 \min_g\Prb(X\ne g(Y))\le\frac{m-1}{2}\le\frac{2^b-1}{2}.
\]
The coefficient $1/2$ in the last bound is sharp.
\end{proposition}

\begin{proof}
Fix a maximizing letter $x_*$ for each posterior. In the expansion of the square defining $m$, the diagonal totals one. The cross terms involving $x_*$ contribute at least $2\sum_{x\ne x_*}p_y(x)$ because $\sqrt{p_y(x_*)p_y(x)}\ge p_y(x)$. The minimizing decoder chooses $x_*$. The Rayleigh quotient of $BB^*$ on the all-ones vector gives $m/N\le\lambda$.

For equality let $Y$ be an ordered pair of independent uniform letters from $[N]$, $N\ge2$, and choose $X$ by selecting a position uniformly. Each posterior is a singleton or a uniform pair. The first inequality is tight, and simultaneous permutation symmetry makes the nonnegative matrix $BB^*$ have constant row sum, its largest eigenvalue. Arbitrarily small independent resampling of $X$ gives sharpness by continuity even under full support.
\end{proof}

\paragraph{Summable errors give tail variables.}
On any common probability space take successive finite observations $X_i$ of alphabet sizes $N_i$. Use Proposition~\ref{prop:decoder} on $(X_i,X_{i+1})$ to define $b_i$ and optimal decoders $g_i$. If $\sum_i b_i<\infty$, the errors $e_i=\Prb(X_i\ne g_i(X_{i+1}))$ are summable. Only finitely many decoding failures occur almost surely. Consequently
\[
 Z_i=\lim_{j\to\infty}g_i\circ g_{i+1}\circ\cdots\circ g_{j-1}(X_j)
\]
exists almost surely for every $i$, since after the last failure increasing $j$ leaves the composition unchanged. Each $Z_i$ is tail measurable, with an arbitrary default if the limit fails. A union bound and the diagonal bound $\Prb(X_i=x)\le\lambda_i$ give
\[
 \max_x\Prb(Z_i=x)\le 2^{b_i}/N_i+\sum_{\ell\ge i}e_\ell .
\]
If $N_i$ tends to infinity along a subsequence, the tail has no atom, since $Z_i$ is constant almost surely on any given atom. If $N_i=N\ge2$ eventually, every letter has mass at least $1-(N-1)2^{b_i}/N$, which tends to $1/N$. A decoder missing a letter would incur at least this error. Every late decoder is therefore a permutation, and after recursive relabeling the observations are eventually constant almost surely.

For $r>1$, the inequality $\sum_\ell z_\ell^r\ge(\max_\ell z_\ell)^r$ gives $H_\infty\ge(1-1/r)H_r$. Thus summable order-$r_i$ deficits from $\log N_i$ at the endpoints also suffice if $\sum_i(\log N_i)/r_i<\infty$. Theorem~\ref{th:obstruction} allows the alphabet sizes to grow in response to the prescribed orders.

\paragraph{Equal fixed alphabets.}
If $X,Y$ both have alphabet size $N$, the Shannon deficit $u=\log N-S(p)$ already controls decoding. With $G=BB^*$, the curvature of $z\ln z$ is at least one on $(0,1]$. Applying the resulting quadratic lower bound at $1/N$ to the eigenvalues gives
\[
 \|G-I/N\|_{\mathrm F}^2\le 2u\ln2,
 \qquad \|B^*B-I/N\|_{\mathrm F}^2\le 2u\ln2 .
\]
For sufficiently small $u$ the second estimate gives $\Prb(Y=y)\ge 1/(2N)$ for every $y$. The optimal error satisfies
\begin{align*}
 \E_y(1-\max_x p_y(x))
 &\le\E_y\left(1-\sum_x p_y(x)^2\right)\\
 &=\sum_{x\ne x'}\sum_y\frac{p(x,y)p(x',y)}{\Prb(Y=y)}
 \le2N\sum_{x\ne x'}G_{xx'}^2\le4Nu\ln2 .
\end{align*}
The penultimate step uses nonnegativity before squaring the sum for $G_{xx'}$. Summable adjacent Shannon deficits therefore suffice for eventual equality up to permutations by the same decoding argument, since both marginals approach uniformity.

\paragraph{A fixed name can still rotate.}
Take $q\ge3$ uniform colours. At step $i$ apply a permutation $\pi$ with probability $1-\eta_i$ and refresh uniformly otherwise, with $\eta_i=2^{-4i}$. Compare the identity and a fixed $q$-cycle. Applying $\pi^{-(i-1)}$ at time $i$ changes the cyclic chain into the identity chain. All corresponding cut spectra of the observations agree, even on longer intervals and after any deletions. Adjacent Shannon deficits are summable by Lemma~\ref{lem:matching}, since the permutation misses with probability at most $\eta_i$ and the marginals are uniform.

For a fixed centered indicator $f$ of one colour, scaled to variance one, the cyclic chain has
\[
 \E[f(X_i)f(X_j)]=\prod_{\ell=i}^{j-1}(1-\eta_\ell)
 \begin{cases}
  1,&q\text{ divides }j-i,\\
  -1/(q-1),&\text{otherwise}.
 \end{cases}
\]
Indeed a refresh gives zero correlation, and without refresh the distinguished colour either returns or moves to a different colour. In the identity chain the correlation tends to a positive limit for fixed $i$. A named observable thus needs an additional convention fixing the permutations.

\section{Conditional interpretation as a modular crossing cost}\label{sec:price}

We give the normalization and limit order for one interpretation of \eqref{eq:calibration}. The probability statements above are independent of the arithmetic input.

For a fixed joint law $P$ on finitely many finite observations with two distinguished endpoints $x,y$, form
\[
 A=\sqrt P\Big/\sum_z\sqrt{P(z)},\qquad Y_n=A^{\otimes n}\otimes A^{\otimes n}.
\]
Group the $n$ copies of each observation into a single word in each of the two factors. Approximate $Y_n$ by $X+G$ to fixed relative Frobenius error in $(0,1)$. Here $X$ is a sum of real arrays, each having matrix rank at most its assigned width on some cut inducing $xx'\mid yy'$ or $xy'\mid yx'$ on the four endpoint words. Each other word may go to either side for each summand. Bound the \emph{sum} of the widths in each orientation by the same integer $w_n$. The sum $X$ lies entrywise on $2^{-b_n}\mathbb Z$ and the unrestricted correction $G$ on $2^{\ell_n}\mathbb Z$, for integers $b_n\ge0$, $\ell_n\ge1$.

Assume the flat crossing bounds of \cite[Hypothesis~2]{one}, namely the converse and integral upper construction for two identity matrices on the two crossed cuts. Require both $b_n\ge C_A n$ for a sufficiently large constant and $\log(1+b_n/\ell_n)=o(n)$. Then \cite[Theorem~1]{one} gives, for the least common positive budget,
\[
 R(P):=\lim_{n\to\infty}\frac{\log w_n}{n}
 =\sqrt2\min_{C} H\big((s_j(C)^2)_j\big),
\]
where $C$ ranges over separating matrices of $\sqrt P$. For each classified pair first discard all other observations in the probability law. The only cut then gives $R(p)=\sqrt2\,S(p)$. Writing $\operatorname{diag}(x)$ for the perfect-copy law of $x$, we get
\[
 \frac{\Delta(p)}{\alpha(p)}
 =\frac{R(\operatorname{diag}(x))+R(\operatorname{diag}(y))-2R(p)}
        {\sqrt2\,\alpha(p)} .
\]
Each rate takes its own copy limit at fixed experiment before any comparison across windows. Under the same assumptions the rates of Theorem~\ref{th:obstruction}, even minimized over deletions, lie between $\sqrt2(\log N_i-\delta_i)$ and $\sqrt2\log N_i$. These interpretations concern Shannon order alone.

\end{document}